\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm,includefoot]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Explicit resultants and unit-orbit certificates for three tangent sections of the sum-of-three-cubes surface at 114},pdfauthor={Rafik Zeraoulia}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\OK}{\mathcal O_K}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\disc}{\operatorname{Disc}}
\newcommand{\Nm}{\operatorname{N}}

\newcommand{\Cform}{\mathcal C}
\newcommand{\pvec}{\mathbf p}
\newcommand{\V}{\mathbf V}
\newcommand{\X}{\mathbf X}
\title{\bfseries Explicit resultants and unit-orbit certificates\\
for three tangent sections of the\\
sum-of-three-cubes surface at \(114\)}
\author{Rafik Zeraoulia\textsuperscript{1,2}\\[5pt]
\begin{minipage}{0.96\textwidth}
\centering\small
\textsuperscript{1} Department of Mathematics, Faculty of Matter Sciences and Computer Science, University of Djilali Bounaama Khemis Miliana, Road of Theniet El-Had, Khemis Miliana 44225, Algeria\\[4pt]
\textsuperscript{2} Laboratory of Pure and Applied Mathematics, Amar Teledji University, \mbox{Laghouat 03000, Algeria}
\end{minipage}\\[5pt]
\small ORCID: \href{https://orcid.org/0000-0002-5436-3320}{0000-0002-5436-3320}}
\date{24 December 2026 \quad\textnormal{(revised preprint)}}
\begin{document}
\maketitle
\begin{abstract}
We study integral points on tangent-plane sections of the affine diagonal
cubic surface associated with the sum-of-three-cubes problem at \(114\).
A closed homogeneous resultant identity reduces the integrality condition
for an individual tangent section to a finite set of binary cubic
equations. We combine a projective residue sieve with exact ideal
identities in cubic number fields. Two complementary certificates
are used: incompatible power-residue symbols for necessary principal
ideals, and a finite unit-orbit obstruction for ideals that are principal.
The latter avoids having to certify a fundamental unit. We establish
three explicit tangent-plane exclusions without a height bound.
The finite computations are checked using Lean~4, PARI/GP and, for the
additional compact residue calculations, independent Python arithmetic.
The certificates are unconditional with respect to BSD and GRH.
The work concerns restricted curves on the surface, not the unrestricted
three-cubes equation. The algebraic number theory bridge is a conventional
proof with exact computational checks rather than an end-to-end Lean
formalization.
\end{abstract}


\section{Introduction}

For an integer \(k\), put
\[
 S_k:\quad \Cform(\X)=k,\qquad
 \Cform(x,y,z)=x^3+y^3+z^3.
\]
The elementary condition \(k\not\equiv\pm4\pmod 9\) is necessary for
\(S_k(\Z)\ne\varnothing\), since the cubic residues modulo \(9\) are
\(0,\pm1\). The converse is a classical open problem. The investigations
of Booker \cite{Booker} and Booker--Sutherland \cite{BS} have furnished
solutions for previously unresolved values, including \(33\) and \(42\).
The value \(114\) remained among the unresolved cases in the latter
study; see also the subsequent methods of Grantham--Walsh \cite{GW}.
The absence of a general Brauer--Manin obstruction for admissible \(k\)
was established by Colliot-Th\'el\`ene--Wittenberg \cite{CTW}.
These results underscore the distinction between searching for points
on the entire surface and studying particular algebraic subcurves.

Here we take the latter approach. Given a rational point \(P\in S_k(\Q)\),
we study \(S_k(\Z)\cap T_P S_k\), where \(T_P S_k\) is its affine tangent
plane. The line-through-the-singularity parametrization of a tangent
section is classical. Effective methods for integral points on genus-zero
curves, including curves with at least three branches at infinity, are
given by Poulakis--Voskos \cite{PV} and Alvanos--Poulakis \cite{AP}.
Explicit solution algorithms for Thue equations go back to work such as
Tzanakis--de Weger \cite{TdW}. Our purpose is not to claim a new general
algorithm for these problems. Rather, we give a specialized closed
resultant formula for diagonal cubic tangent sections and an exact
certificate pipeline, adapted to three concrete sections at \(k=114\).
In particular, we use finite residue computations to avoid the need
to expand very large algebraic units or certify a full class group
or system of fundamental units in the final verification.

The main concrete conclusion is the following.

\begin{theorem}\label{thm:main}
There is no triple \((x,y,z)\in\Z^3\) satisfying \(x^3+y^3+z^3=114\)
together with any one of the following equations:
\begin{align}
 5929x+289y+21904z&=95874, \label{eq:p29}\\
 5929x+10201y+84100z&=424194, \label{eq:p61}\\
 6400x+14161y+218089z&=1072626. \label{eq:p97}
\end{align}
The corresponding tangent points are
\[
 P_{29}=\frac{(-77,-17,148)}{29},\qquad
 P_{61}=\frac{(77,101,290)}{61},\qquad
 P_{97}=\frac{(80,119,467)}{97}.
\]
\end{theorem}

The proof uses finite exact computational certificates. It does not
impose any upper bound on \(\max(|x|,|y|,|z|)\) for points on the three
planes. It does not assert that an arbitrary integral point on \(S_{114}\)
would lie on one of these planes.

\begin{corollary}
The same exclusion holds for every plane obtained from
\eqref{eq:p29}--\eqref{eq:p97} by permuting the coordinates.
\end{corollary}
\begin{proof}
The polynomial \(\Cform\) is invariant under all permutations of
\(x,y,z\).
\end{proof}

\section{Resultants of tangent-direction forms}

Let \(P=(A,B,C)/q\in S_k(\Q)\), \(q>0\), with \(A,B,C,q\in\Z\).
Write
\[
 S=A^3+B^3+C^3=kq^3,\qquad
 h=\gcd(A^2,B^2,C^2),\qquad \pvec=(A,B,C).
\]
Assume \(k\ne0\), so \(h>0\). In the saturated lattice
\[
 L=\{(v_1,v_2,v_3)\in\Z^3:
 A^2v_1+B^2v_2+C^2v_3=0\}
\]
take a \(\Z\)-basis \(\mathbf u,\mathbf v\).
For \(\V=a\mathbf u+b\mathbf v\), define homogeneous forms
\[
 F(a,b)=\sum_{i=1}^3 V_i^3,\qquad
 Q(a,b)=\sum_{i=1}^3 p_i V_i^2.
\]
We use the homogeneous resultant in degrees \(3,2\), even if
a leading coefficient in one affine chart vanishes.

\begin{proposition}[Explicit resultant and discriminant]\label{prop:res}
The following identities hold:
\begin{align}
 |\Res(F,Q)|
 &=\frac{\big|(A^3+B^3)(A^3+C^3)(B^3+C^3)S^2\big|}{h^6},
 \label{eq:rawres}\\
 \disc(F)
 &=-\frac{27 S(A^3-B^3-C^3)(A^3-B^3+C^3)
 (A^3+B^3-C^3)}{h^6}. \label{eq:rawdisc}
\end{align}
In particular, if \(k\) is neither a rational cube nor twice a rational
cube, then both quantities are nonzero.
\end{proposition}

\begin{proof}
Permute the coordinates if necessary to have \(A\ne0\).
First use the (not necessarily saturated) basis
\((B^2,-A^2,0),(C^2,0,-A^2)\). In this basis the two forms are
\[
 \begin{split}
 F_0(a,b)&=(B^2a+C^2b)^3-A^6(a^3+b^3),\\
 Q_0(a,b)&=A(B^2a+C^2b)^2+B A^4a^2+C A^4b^2.
 \end{split}
\]
For \(F_0=f_0a^3+f_1a^2b+f_2ab^2+f_3b^3\) and
\(Q_0=g_0a^2+g_1ab+g_2b^2\), their Sylvester determinant is
\[
 \det\begin{pmatrix}
 f_0&f_1&f_2&f_3&0\\
 0&f_0&f_1&f_2&f_3\\
 g_0&g_1&g_2&0&0\\
 0&g_0&g_1&g_2&0\\
 0&0&g_0&g_1&g_2
 \end{pmatrix}.
\]
Substituting
\[
\begin{aligned}
 (f_0,f_1,f_2,f_3)&=(B^6-A^6,3B^4C^2,3B^2C^4,C^6-A^6),\\
 (g_0,g_1,g_2)&=(AB^4+BA^4,2AB^2C^2,AC^4+CA^4)
\end{aligned}
\]
and expanding gives
\[
 \Res(F_0,Q_0)=A^{12}(A^3+B^3)(A^3+C^3)(B^3+C^3)S^2.
\]
Similarly, substitution into the binary cubic discriminant
\(f_1^2f_2^2-4f_0f_2^3-4f_1^3f_3-27f_0^2f_3^2+
18f_0f_1f_2f_3\) gives \(A^{12}\) times the numerator
in \eqref{eq:rawdisc}. Both expansion identities can also be
reproduced by symbolic integer-polynomial arithmetic in the
accompanying pilot script.

The cross product of the displayed basis vectors is
\(A^2(A^2,B^2,C^2)\); the cross product of a saturated basis of \(L\) is,
up to sign, \((A^2,B^2,C^2)/h\).
Thus the change-of-basis determinant has absolute value \(A^2h\).
Both the resultant of degrees \(3,2\) and the discriminant of a binary
cubic transform by the sixth power of the change-of-basis determinant.
Dividing by \((A^2h)^6\) proves the identities.

A vanishing pair sum in \eqref{eq:rawres} would imply
\(k=(A/q)^3\), \((B/q)^3\), or \((C/q)^3\). A vanishing signed
sum in \eqref{eq:rawdisc}, with \(S\ne0\), would imply that \(k\) is
twice one of these cubes. This proves the nonvanishing assertion.
\end{proof}

\begin{proposition}[Finite reduction for a fixed tangent section]\label{prop:reduction}
Suppose \(k\ne0\) is neither a rational cube nor twice a rational cube.
Every integral point of \(S_k\cap T_PS_k\), other than \(P\) itself if
it is integral, is obtained from a primitive pair \((a,b)\in\Z^2\)
with \(F(a,b)=d\), where \(d\) is a positive divisor of
\[
 27|\Res(F,Q)|.
\]
Given such a pair one tests whether \(r=-3Q(a,b)/d\) is integral
and whether \(\pvec+r(a\mathbf u+b\mathbf v)\) is divisible by \(q\)
coordinatewise. In particular the integral-point problem on the
fixed tangent section is effectively finite.
\end{proposition}
\begin{proof}
The tangent plane has equation
\(
 A^2x+B^2y+C^2z=kq^2.
\)
For an integral point \(\X\) on it, the vector \(q\X-\pvec\)
belongs to \(L\). If it is nonzero write it as \(r\V\),
where \(0\ne r\in\Z\) and \(\V=a\mathbf u+b\mathbf v\)
is primitive. Then \(\gcd(a,b)=1\).
Expansion of \(\Cform(\pvec+r\V)=\Cform(\pvec)\) gives
\[
 r^2\big(3Q(a,b)+rF(a,b)\big)=0.
\]
Hence \(rF+3Q=0\). Nonvanishing of the resultant ensures \(F(a,b)\ne0\)
for a nonzero pair with this relation. Replacing \(r,\V\) by their
negatives if necessary, assume \(d=F(a,b)>0\); then \(d\mid 3Q(a,b)\).
For any prime \(\ell\), one of \(a,b\) is a unit modulo \(\ell\).
In that affine chart, the resultant B\'ezout identity, evaluated at
\(a/b\) or \(b/a\) in \(\Z_\ell\), gives
\[
 v_\ell(d)\le v_\ell(\Res(F,3Q)).
\]
Both charts have the same absolute homogeneous resultant, and
\(\Res(F,3Q)=3^3\Res(F,Q)\) in absolute value. Therefore \(d\) divides
the displayed constant. Conversely, the stated integrality tests
together with the tangent relation recover an integral point by
\(\X=(\pvec+r\V)/q\).

By \eqref{eq:rawdisc}, \(F\) is squarefree. For an irreducible \(F\),
each equation \(F(a,b)=d\) is an effectively solvable Thue equation
\cite{TdW}. In the reducible case, every integral factor has a
nonzero value dividing the fixed integer (after accounting for the
content). Fixing the value of a linear factor restricts the search
to an affine line, and the remaining quadratic or linear factors
give nonconstant univariate equations there: constancy of the
quadratic on a nonzero level of the linear form would force it
to be a scalar multiple of the square of that linear form.
Squarefreeness excludes this. Thus the search is finite there as well.
\end{proof}

\section{Prime denominator normalization and the local sieve}

We now restrict to \(k=114\) and a prime \(q\ne3\).
For a primitive rational representation \(P=\pvec/q\), the
cubefreeness of \(114\) gives \(\gcd(A,B,C)=1\): if a prime divides
all three numerators, it cannot divide \(q\), and its cube would
divide \(114\). Thus \(h=1\). For a putative integral point,
\(r\V\equiv-\pvec\pmod q\); here \(\pvec\not\equiv0\pmod q\),
so \(q\nmid r\).
Define the index-\(q\) sublattice
\[
 L_q=\{\V\in L:\V\bmod q\in\F_q\,(\pvec\bmod q)\}.
\]
Indeed, the reduction of \(L\) is the two-dimensional kernel of
the primitive normal modulo \(q\), and \(\pvec\) spans a line in
that kernel. Using a basis of \(L_q\) to express \(\V\), which is
still primitive as a vector in \(L\), gives a primitive coordinate pair
\((a,b)\) in \(L_q\).

The unnormalized forms in this basis have coefficients divisible by
\(q^2\). To see this, write \(\V=\lambda\pvec+q\mathbf Z\), where
\(\lambda\) is an integral linear form in \(a,b\) and \(\mathbf Z\)
is a vector of integral linear forms. The tangent relation gives
\(q\sum p_i^2 Z_i=-\lambda S\), and expansion yields
\[
 \sum V_i^3=-2\lambda^3 S+3\lambda q^2\sum p_i Z_i^2+
 q^3\sum Z_i^3,\quad
 \sum p_i V_i^2=-\lambda^2 S+q^2\sum p_i Z_i^2.
\]
Also \(p_i\equiv-q\pmod3\) for all \(i\): modulo~9, the three summand
cubes must sum to \(-3\) if \(q\equiv1\pmod3\) and to \(3\) otherwise.
The tangent relation then gives \(\sum V_i\equiv0\pmod3\).
Both pure cubic coefficients of \(\sum V_i^3\) are divisible by~3,
as are the mixed coefficients. Consequently the forms
\begin{equation}\label{eq:fg}
 f_q(a,b)=\frac{\sum V_i^3}{3q^2},\qquad
 g_q(a,b)=\frac{\sum p_i V_i^2}{q^2}
\end{equation}
have integer coefficients and satisfy \(rf_q+g_q=0\). From
\eqref{eq:rawres}, the index-\(q\) basis change multiplies the
resultant by \(q^6\); rescaling the two forms multiplies it by
\((3q^2)^{-2}(q^2)^{-3}\). We obtain the useful identity
\begin{equation}\label{eq:normres}
 R_q:=|\Res(f_q,g_q)|
 =38^2q^2\big|(A^3+B^3)(A^3+C^3)(B^3+C^3)\big|.
\end{equation}
For any putative integral point, choose the sign of the primitive
direction to have \(d=f_q(a,b)>0\). As before \(d\mid g_q(a,b)\) and
\(d\mid R_q\).

\subsection{Explicit data for the three sections}
For the points in Theorem~\ref{thm:main}, the following bases of \(L_q\)
are used throughout:
\begin{center}
\begin{tabular}{rll}
\toprule
\(q\)&\(\mathbf u\)&\(\mathbf v\)\\
\midrule
29&\((-745,353,197)\)&\((-797,-475,222)\)\\
61&\((1713,-1177,22)\)&\((-643,-2553,355)\)\\
97&\((-3859,435,85)\)&\((134,-5497,353)\)\\
\bottomrule
\end{tabular}
\end{center}
They have cross products equal, up to sign, to
\(q(A^2,B^2,C^2)\), and their reductions modulo \(q\) belong to
the line spanned by \(\pvec\). Direct coefficient comparison gives
\begin{align*}
 f_{29}&=-143425a^3-586122a^2b-456452ab^2-238800b^3,\\
 g_{29}&=-46506a^2-86556ab-54046b^2,\\
 f_{61}&=304224a^3-1457504a^2b-1870586ab^2-1510443b^3,\\
 g_{61}&=98362a^2+118756ab+195292b^2,\\
 f_{97}&=-2032977a^3+101806a^2b+1390764ab^2-5882896b^3,\\
 g_{97}&=129370a^2-66300ab+388506b^2.
\end{align*}
In particular, the absolute resultants factor as
\begin{align*}
 R_{29}&=2^3 19^2 29^2\cdot47\cdot71\cdot131\cdot4909\cdot39229\cdot24709,\\
 R_{61}&=2^3 19^2 61^2\cdot17\cdot23\cdot89\cdot367
            \cdot8353\cdot65011\cdot67699,\\
 R_{97}&=2^3 19^2 97^2\cdot61\cdot181\cdot199\cdot293\cdot547
            \cdot187129\cdot176677.
\end{align*}
The factorizations, the primality of their factors by bounded trial
division, and the Sylvester determinants are included among the finite
Lean checks. There are \(2304,4608,4608\) positive divisors, respectively.

\subsection{Necessary residue classes}
For a prime \(\ell\mid R_q\) or an auxiliary prime and a potential
divisor \(d\), put \(e=v_\ell(d)\). A primitive pair modulo a power
of \(\ell\) is a unit multiple of one of the two projective
representatives \((t,1),(1,t)\), with \(\ell\mid t\) in the second
chart. For a representative \((a_0,b_0)\), require
\[
 \ell^e\mid f_q(a_0,b_0),g_q(a_0,b_0),\qquad
 \ell^{e+1}\nmid f_q(a_0,b_0).
\]
For \(e>0\) one can first find common roots modulo \(\ell\) and lift
them successively to \(\ell^e\). The next residue digit determines
the valuation and quotient. At \(\ell=3\), where \(e=0\) in our data,
we work modulo \(9\). Scaling the pair by a unit multiplies the
cubic quotient by its cube, so \(d/\ell^e\) and
\(f_q(a_0,b_0)/\ell^e\) must have the same cubic-unit class:
\[
 \chi_\ell(w)=
 \begin{cases}
 \min(w\bmod9,-w\bmod9),&\ell=3,\\
 w^{(\ell-1)/3}\bmod\ell,&\ell\equiv1\pmod3,\\
 1,&\text{otherwise}.
 \end{cases}
\]
The first case uses the least nonnegative representatives in
\(\Z/9\Z\). For \(\ell=3\) and \(\ell=q\), also impose on the
normalized direction the existence of the unique residue
\(r\equiv-(g_q/\ell^e)/(f_q/\ell^e)\pmod\ell\) such that
\(\pvec+r\V\) is respectively \(-q(1,1,1)\pmod3\) or
zero modulo \(q\). The product \(r\V\) is unchanged by the scaling
of the direction. Here the congruence at \(3\) follows from
\(x^3+y^3+z^3\equiv -3\pmod9\).

Table~\ref{tab:sieve} lists the supersets of allowed classes that
suffice. All other needed classes at \(q\) with \(e=0\) are left
unrestricted. These are necessary tests, not assertions of
local solubility of the corresponding binary cubic equations.

\begin{table}[htbp]
\centering
\caption{Necessary cubic-unit classes for the projective sieve. A dash means no class survives.}\label{tab:sieve}
\begin{tabular}{rrccc}
\toprule
\(\ell\)&\(e\)&\(q=29\)&\(q=61\)&\(q=97\)\\
\midrule
2&0&\(1\)&\(1\)&\(1\)\\
2&1,2,3&--&--&--\\
3&0&\(1\)&\(1\)&\(1\)\\
7&0&\(4\)&\(2\)&\(4\)\\
19&0&\(1,7,11\)&\(1,7,11\)&\(1,7,11\)\\
19&1&\(7\)&\(7\)&\(1\)\\
19&2&--&--&--\\
\(q\)&1,2&--&--&--\\
\bottomrule
\end{tabular}
\end{table}
Applying these tests leaves the counts in Table~\ref{tab:counts}.
The candidate lists can be read from the first column of each of
the certificate tables in Sections~\ref{sec:kummer} and~\ref{sec:orbit}.
In particular every remaining \(d\) is squarefree and coprime to
the leading coefficient of \(f_q\). The tables and candidate
coverage are verified by kernel-reduced finite computations in Lean;
the supplemental symbolic-arithmetic script independently reproduces
the candidate counts and lists.

\begin{table}[htbp]
\centering
\caption{Divisor reduction after the listed prime tests.}\label{tab:counts}
\begin{tabular}{r rrrrrr}
\toprule
\(q\)&Initial&\(2\)&\(3\)&\(7\)&\(19\)&\(q\)\\
\midrule
29&2304&576&192&64&30&8\\
61&4608&1152&384&128&55&21\\
97&4608&1152&384&128&58&18\\
\bottomrule
\end{tabular}
\end{table}

\section{The necessary ideal identity}\label{sec:ideal}

For uniform signs, set \(H(a,b)=-f_{29}(a,b)\) when \(q=29\)
and \(H(a,b)=f_q(a,b)\) otherwise. Write
\(H(a,b)=c a^3+B_1a^2b+C_1ab^2+D_1b^3\).
In particular \(c=143425,304224,-2032977\) in the three cases.
Let \(\theta\) satisfy
\begin{equation}\label{eq:theta}
 T^3+B_1T^2+cC_1T+c^2D_1=0.
\end{equation}
For the data below, \(K=\Q(\xi)=\Q(\theta)\) is a cubic field
with signature \((1,1)\), and \(\theta\) is integral.
By evaluating \eqref{eq:theta} one gets the norm identity
\begin{equation}\label{eq:norm}
 \Nm_{K/\Q}(c a-\theta b)=c^2H(a,b).
\end{equation}
The polynomial for \(\xi\) is as follows in the three cases:
\begin{align*}
 M_{29}(T)&=T^3+T^2+4407278594T+94884494877500,\\
 M_{61}(T)&=T^3-T^2-19955986332T-1260971046505512,\\
 M_{97}(T)&=T^3-77728475713T-1091895339252347700.
\end{align*}
The corresponding integral elements and field discriminants are
\begin{align*}
 \theta_{29}&=\frac{-\xi^2+38037\xi-5854130000}{14925},
 &\disc K_{29}&=-657115901532037413851,\\
 \theta_{61}&=8\xi+485832,
 &\disc K_{61}&=-30820351701955780352612,\\
 \theta_{97}&=\frac{\xi^2+115897\xi-64296361104}{367681},
 &\disc K_{97}&=-59524818122484573612102923.
\end{align*}
The exact ideal checker verifies the field data, the polynomial
relations \eqref{eq:theta}, and the ideal norms
\[
 \Nm(J)=c^2,\qquad J=(c,\theta)\subseteq\OK.
\]
The cubics are irreducible (the first reduced polynomial has no root
modulo~41; the additional irreducibility checks are made by PARI).
All computations are in the maximal orders, not just in the
possibly nonmaximal orders \(\Z[\theta]\).

\begin{lemma}\label{lem:ideal}
For any remaining \(d=f_q(a,b)>0\) with
\(\gcd(a,b)=1\) and \(d\mid g_q(a,b)\), there is a necessary ideal
identity
\begin{equation}\label{eq:ideal}
 (c a-\theta b)=I_d:=J\prod_{\ell\mid d}\mathfrak p_\ell,\qquad
 \mathfrak p_\ell=(\ell,\theta-c t_\ell),
\end{equation}
where \(t_\ell\) is the unique common slope modulo \(\ell\)
in Table~\ref{tab:slopes}.
\end{lemma}
\begin{proof}
Since every \(\ell\mid d\) is coprime to \(c\), \(b\) must be a
unit modulo \(\ell\), by primitivity and \(f_q(a,b)\equiv0\pmod\ell\).
Necessarily \(t_\ell=a/b\) satisfies
\(f_q(t_\ell,1)=g_q(t_\ell,1)=0\) modulo \(\ell\).
The table gives the unique common root and
\(\Nm(\mathfrak p_\ell)=\ell\), verified exactly. Thus
\(c a-\theta b\) belongs to \(J\) and each
\(\mathfrak p_\ell\). The ideals on the right have pairwise coprime
norms. Their product divides the principal ideal on the left
and both have norm \(c^2d\) by \eqref{eq:norm} and squarefreeness
of \(d\). Equality of the two integral ideals follows.
\end{proof}

\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{4pt}
\caption{Unique common slopes and their scaled residues \(c t_\ell\bmod\ell\).}\label{tab:slopes}
\begin{tabular}{rrr|rrr|rrr}
\toprule
\multicolumn{3}{c|}{\(q=29\)}&\multicolumn{3}{c|}{\(q=61\)}&\multicolumn{3}{c}{\(q=97\)}\\
\(\ell\)&\(t_\ell\)&\(ct_\ell\)&\(\ell\)&\(t_\ell\)&\(ct_\ell\)&\(\ell\)&\(t_\ell\)&\(ct_\ell\)\\
\midrule
$19$ & $12$ & $4$ & $17$ & $5$ & $11$ & $19$ & $5$ & $1$ \\
$47$ & $38$ & $30$ & $19$ & $3$ & $7$ & $61$ & $59$ & $60$ \\
$71$ & $11$ & $55$ & $23$ & $2$ & $6$ & $181$ & $130$ & $140$ \\
$131$ & $45$ & $17$ & $89$ & $85$ & $1$ & $199$ & $141$ & $191$ \\
$4909$ & $1494$ & $4009$ & $367$ & $232$ & $363$ & $293$ & $73$ & $109$ \\
$39229$ & $37230$ & $18186$ & $8353$ & $3401$ & $4773$ & $547$ & $200$ & $93$ \\
$24709$ & $14360$ & $13723$ & $65011$ & $58256$ & $29601$ & $176677$ & $36947$ & $58561$ \\
 &  &  & $67699$ & $3679$ & $40228$ & $187129$ & $873$ & $129644$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Power-residue witnesses for the denominator-29 section}\label{sec:kummer}
For \(q=29\), the necessary ideal \(I_d\) is never principal,
as shown by the following certificate. The stored algebraic numbers
are compact products of rational polynomials in \(\xi\) with signed
integer exponents. Exact prime-ideal valuation computations in
PARI/GP establish the identities
\begin{equation}\label{eq:p42}
 (U)=\OK,\qquad (\alpha_d)=I_d^{42}
\end{equation}
for one unit \(U\) and for all eight candidate values of \(d\).
No class group order is needed for verification of \eqref{eq:p42}.

\begin{lemma}[Power-residue obstruction]\label{lem:kummer}
Let \(K\) be a cubic field of signature \((1,1)\).
Suppose \((\alpha)=I^m\) for a fractional ideal \(I\),
\(U\in\OK^\times\), and \(\ell\) is an odd prime dividing \(m\).
If the class of \(U\) is nontrivial modulo \(\ell\)-th powers of
units, and two places with residue fields \(\F_{p_1},\F_{p_2}\)
force distinct exponents \(j\bmod\ell\) in the identity
\(\alpha/U^j\in K^{\times\ell}\), then \(I\) is not principal.
\end{lemma}
\begin{proof}
If \(I=(\beta)\), then \(\alpha=\beta^m\epsilon\) for a unit
\(\epsilon\). By Dirichlet's unit theorem the unit rank is one
and the roots of unity are \(\{\pm1\}\). Since \(\ell\) is odd,
the unit quotient modulo \(\ell\)-th powers is cyclic of order
\(\ell\). The nontrivial class of \(U\) generates it, so for one
\(j\bmod\ell\) we have \(\epsilon/U^j\in(\OK^\times)^\ell\).
As \(\ell\mid m\), also \(\alpha/U^j\in K^{\times\ell}\).
This contradicts incompatible necessary exponents at the two places.
\end{proof}

At a degree-one prime with \(\ell\mid p-1\), the power symbol of
a local unit \(z\) is \(z^{(p-1)/\ell}\) in \(\F_p^\times\).
The compact factors can be raised to exponents reduced modulo
\(\ell\); the factors with nonzero reduced exponents have nonzero
residues at the witness places. The omitted powers do not affect
the class in \(K^\times/K^{\times\ell}\).
For \(\ell=7\) the witness primes are \(1009,1051\);
for \(\ell=3\) they are \(1009,1021\).
The respective residues of \(\xi\) are \(354,210,832\).
The unit symbols are \((302,801)\) for \(\ell=7\) and
\((374,368)\) for \(\ell=3\). They are nontrivial, so the
unit class is a generator as required in Lemma~\ref{lem:kummer}.
Table~\ref{tab:kummer} lists the symbols of \(\alpha_d\) and the
forced exponents. The incompatible exponents rule out each ideal
\(I_d\) in \eqref{eq:ideal}. This proves \eqref{eq:p29} in
Theorem~\ref{thm:main}.

\begin{table}[htbp]
\centering\small
\caption{All eight denominator-29 candidates and incompatible power-residue exponents. Symbol values are listed in the two witness residue fields.}\label{tab:kummer}
\begin{tabular}{rrrrrr}
\toprule
\(d\)&\(\ell\)&\(\chi(\alpha_d)_1\)&\(\chi(\alpha_d)_2\)&\(j_1\)&\(j_2\)\\
\midrule
$1349$ & $7$ & $431$ & $491$ & $6$ & $2$ \\
$1161323$ & $7$ & $302$ & $217$ & $1$ & $3$ \\
$5138999$ & $7$ & $859$ & $396$ & $4$ & $5$ \\
$82453933$ & $7$ & $431$ & $396$ & $6$ & $5$ \\
$192575161$ & $7$ & $859$ & $1$ & $4$ & $0$ \\
$364868929$ & $7$ & $394$ & $1$ & $2$ & $0$ \\
$13672836431$ & $3$ & $634$ & $368$ & $2$ & $1$ \\
$18416877859$ & $7$ & $431$ & $402$ & $6$ & $4$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Unit-orbit witnesses for the other two sections}\label{sec:orbit}

For \(q=61,97\), the earlier power-residue obstruction cannot simply
be repeated: all 39 remaining ideals are principal. Precisely, the
frozen compact data verify
\begin{equation}\label{eq:principal}
 (U)=\OK,\qquad (\alpha_d)=I_d
\end{equation}
in each field, for a single stored unit per field and for every
remaining candidate \(d\). Equality \eqref{eq:ideal} would therefore
require
\[
 c a-\theta b=\alpha_d\epsilon,\qquad \epsilon\in\OK^\times.
\]
We use the following finite obstruction to the existence of such
an element in the two-dimensional rational span of \(1,\theta\).

\begin{lemma}[Unit-orbit obstruction]\label{lem:orbit}
Let \(K=\Q(\xi)\) be a cubic field of signature \((1,1)\), with
\(\xi\) integral and monic defining polynomial \(M\).
Let \(p\) be an odd prime at which \(M\) has three distinct roots
\(r_1,r_2,r_3\) modulo \(p\).
Let \(\theta,\alpha\in\OK\), \(U\in\OK^\times\), and write
\(\theta_i,\alpha_i\) for their reductions at the three places.
Set \(U_+=\Nm_{K/\Q}(U)U\) and
\(u_i=U_+\bmod\mathfrak P_i\).
Suppose \(\theta_1,\theta_2,\theta_3\) are distinct and the tuple
\((u_1,u_2,u_3)\) has order \(p-1\) in \((\F_p^\times)^3\).
If
\begin{equation}\label{eq:orbit}
 (\theta_2-\theta_3)\alpha_1u_1^j+
 (\theta_3-\theta_1)\alpha_2u_2^j+
 (\theta_1-\theta_2)\alpha_3u_3^j\ne0\pmod p
\end{equation}
for every \(0\le j<p-1\), then no unit multiple of \(\alpha\)
belongs to \(\Z+\Z\theta\).
\end{lemma}

\begin{proof}
The three distinct simple roots imply \(p\nmid\disc M\), hence
\(p\nmid[\OK:\Z[\xi]]\). Reduction by evaluation at \(r_i\)
extends to \(\OK\) and the three corresponding localizations,
with residue fields \(\F_p\).
The norm of a unit is \(\pm1\); since \([K:\Q]=3\),
the indicated \(U_+\) has norm one. Dirichlet's unit theorem
identifies the norm-one subgroup with \(\langle\epsilon_0\rangle
\cong\Z\). Every unit differs from a power of \(\epsilon_0\)
by a sign. Write \(U_+=\epsilon_0^n\). The ambient finite
group \((\F_p^\times)^3\) has exponent \(p-1\).
If the residue of \(\epsilon_0^n\) has order \(p-1\), the
residue of \(\epsilon_0\) has order \(p-1\) and
\(\gcd(n,p-1)=1\). Thus every unit reduces to a global sign
times \((u_1^j,u_2^j,u_3^j)\) for some \(j\) in the indicated
range. No fundamental-unit computation is needed to conclude this.

The reduction of an element in \(\Z+\Z\theta\) belongs to
the plane spanned by \((1,1,1)\) and
\((\theta_1,\theta_2,\theta_3)\) over \(\F_p\).
The linear functional with coefficients
\((\theta_2-\theta_3,\theta_3-\theta_1,\theta_1-\theta_2)\)
vanishes on that plane. It is nonzero by the assumed distinctness.
The global sign does not affect its vanishing.
Condition \eqref{eq:orbit} says that it is nonzero for every
possible residue of a unit multiple of \(\alpha\), a contradiction.
\end{proof}

For the compact witnesses in \eqref{eq:principal}, all factors
have nonzero residue and denominators invertible at each of their
three witness roots. The sign of the norm is recovered exactly
from the product of the three raw unit residues, which is the norm
modulo \(p\) and is either \(1\) or \(-1\). The
\(u_i\) listed in Table~\ref{tab:primes} are normalized in this way.

For clarity, the order test in Lemma~\ref{lem:orbit} can use a
straightforward exhaustive calculation: start from \((1,1,1)\),
multiply componentwise by \((u_1,u_2,u_3)\) modulo \(p\),
check that the initial tuple occurs next at step \(p-1\), and
evaluate the linear expression at each of the \(p-1\)
tuples before that return. This bounded computation is exact,
and it tests the entire orbit rather than a sample of exponents.

Tables~\ref{tab:orbits61} and~\ref{tab:orbits97} list all surviving
candidate divisors and the witness prime and generator residues
for each. Combining the corresponding rows of
Table~\ref{tab:primes} with those tables gives condition
\eqref{eq:orbit} for all 39 candidates.
As \(c a-\theta b\in\Z+\Z\theta\), Lemma~\ref{lem:orbit}
contradicts \eqref{eq:principal} and \eqref{eq:ideal}.
This proves \eqref{eq:p61} and \eqref{eq:p97} and completes
the proof of Theorem~\ref{thm:main}.

\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{4pt}
\caption{Distinct roots, integral-element reductions and normalized unit residues at the eleven split witness primes.}\label{tab:primes}
\begin{tabular}{rrlll}
\toprule
\(q\)&\(p\)&\((r_1,r_2,r_3)\)&\((\theta_1,\theta_2,\theta_3)\)&\((u_1,u_2,u_3)\)\\
\midrule
$61$ & $571$ & $(43,49,480)$ & $(255,303,325)$ & $(533,37,93)$ \\
$61$ & $827$ & $(210,713,732)$ & $(409,298,450)$ & $(239,642,799)$ \\
$61$ & $947$ & $(46,272,630)$ & $(389,303,326)$ & $(478,168,828)$ \\
$61$ & $971$ & $(417,755,771)$ & $(755,546,674)$ & $(748,491,38)$ \\
$61$ & $983$ & $(256,799,912)$ & $(312,724,645)$ & $(960,11,610)$ \\
$61$ & $1013$ & $(106,406,502)$ & $(440,814,569)$ & $(945,111,880)$ \\
$61$ & $1093$ & $(11,219,864)$ & $(628,106,894)$ & $(692,18,260)$ \\
$97$ & $1699$ & $(7,17,1675)$ & $(984,485,364)$ & $(77,183,1556)$ \\
$97$ & $1709$ & $(503,1407,1508)$ & $(798,1046,599)$ & $(499,924,140)$ \\
$97$ & $1973$ & $(5,302,1666)$ & $(1489,1044,230)$ & $(1435,1038,1207)$ \\
$97$ & $2239$ & $(59,442,1738)$ & $(568,2137,722)$ & $(217,394,1211)$ \\
\bottomrule
\end{tabular}
\end{table}
\begin{table}[htbp]
\centering\small
\caption{All 21 remaining divisors for \(q=61\) and the orbit witnesses.}\label{tab:orbits61}
\begin{tabular}{rrl}
\toprule
\(d\)&\(p\)&\((\alpha_1,\alpha_2,\alpha_3)\)\\
\midrule
$17$ & $947$ & $(234,844,709)$ \\
$143497$ & $571$ & $(447,524,430)$ \\
$743417$ & $827$ & $(177,291,76)$ \\
$1286281$ & $571$ & $(282,96,81)$ \\
$6025211$ & $1013$ & $(355,785,668)$ \\
$405603629$ & $983$ & $(20,329,834)$ \\
$565489747$ & $947$ & $(329,903,147)$ \\
$1339645787$ & $947$ & $(137,189,239)$ \\
$1946143153$ & $947$ & $(326,390,514)$ \\
$6275182897$ & $827$ & $(790,276,547)$ \\
$40345631567$ & $827$ & $(304,215,767)$ \\
$50858806051$ & $1093$ & $(652,875,69)$ \\
$855585987211$ & $971$ & $(19,305,941)$ \\
$2026884075731$ & $947$ & $(730,124,595)$ \\
$4773298954427$ & $827$ & $(420,806,45)$ \\
$17737213709429$ & $571$ & $(531,246,162)$ \\
$143755732181807$ & $571$ & $(215,44,199)$ \\
$7222001318048051$ & $971$ & $(302,754,752)$ \\
$13492040796793639$ & $827$ & $(293,479,262)$ \\
$4357929177364345397$ & $971$ & $(171,548,367)$ \\
$20413457725548775807$ & $571$ & $(44,349,315)$ \\
\bottomrule
\end{tabular}
\end{table}
\begin{table}[htbp]
\centering\small
\caption{All 18 remaining divisors for \(q=97\) and the orbit witnesses.}\label{tab:orbits97}
\begin{tabular}{rrl}
\toprule
\(d\)&\(p\)&\((\alpha_1,\alpha_2,\alpha_3)\)\\
\midrule
$19$ & $1699$ & $(1079,851,70)$ \\
$17873$ & $1709$ & $(1078,378,34)$ \\
$187129$ & $1699$ & $(166,145,1629)$ \\
$3235013$ & $1699$ & $(1528,1015,1200)$ \\
$33870349$ & $1973$ & $(990,1459,397)$ \\
$707534749$ & $1709$ & $(848,1064,1471)$ \\
$10301505839$ & $1699$ & $(564,791,1205)$ \\
$12231584153$ & $1699$ & $(1352,346,140)$ \\
$29991351959$ & $1699$ & $(687,916,13)$ \\
$112008447721$ & $1699$ & $(1420,1008,1284)$ \\
$665566766783$ & $1699$ & $(315,776,572)$ \\
$1864572556859$ & $1699$ & $(739,392,371)$ \\
$5428434704579$ & $1699$ & $(487,835,1009)$ \\
$120467584787723$ & $1973$ & $(14,1397,538)$ \\
$184052759983811$ & $1699$ & $(920,794,190)$ \\
$1103159411241211$ & $1699$ & $(1498,116,584)$ \\
$199671853434659191$ & $1699$ & $(643,1315,1198)$ \\
$4171045733903018791$ & $2239$ & $(2146,855,2226)$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Verification protocol and limitations}\label{sec:verification}

There are two components to the proof: the conventional mathematical
reductions and the exact finite data. The compact factors are stored as
lists of tuples \((a_0,a_1,a_2,e)\) denoting products of
\[
 (a_0+a_1\xi+a_2\xi^2)^e,\qquad a_i\in\Q,\quad e\in\Z.
\]
These avoid expanding algebraic units of enormous height.
To verify an identity of fractional ideals, factor the principal
ideals of the individual factors in the maximal order, add their
prime-ideal exponents with the weights \(e\), and compare to the
required ideal factorization. This procedure verifies the identities
\eqref{eq:p42} and \eqref{eq:principal} directly, without assuming
the completeness of a class-group computation. Integer
factorizations used by the exact verifier are required to be proven.
The class-group computations used in discovery are not hypotheses
of the proof. In particular neither BSD nor GRH is invoked.

The verification boundary is summarized in
Table~\ref{tab:verification}. The numerical Lean computations use
the kernel reduction tactic \texttt{decide}, not
\texttt{native\_decide}; the packaged modules contain no
\texttt{sorry} or extra axioms. The printed axiom audit for the
first certificate contains only standard foundational axioms of Lean
where needed; the aggregate orbit and coverage checks also build
successfully. The geometric-to-algebraic bridge and the algebraic
number theory have not been formalized end to end.
In particular, the algebraic-number-field ideal identities
are checked externally in PARI/GP, and the compact residue
calculations for \(q=61,97\) are checked in PARI/GP and Python,
then linked to the finite Lean witness rows by a transcript checker.

\begin{table}[htbp]
\centering\small
\caption{Scope of the verification.}\label{tab:verification}
\begin{tabular}{@{}p{0.55\textwidth}p{0.38\textwidth}@{}}
\toprule
Component&Verification\\
\midrule
Lattice and coefficient constants, numerical Sylvester determinants,
factorization checks and local divisor tables&Lean 4.19.0\\
Eight incompatible power-symbol witnesses and their compact residues
at \(q=29\)&Lean and PARI/GP\\
Thirty-nine unit-orbit tests, field residue evaluations and candidate
coverage&Lean and PARI/GP\\
Compact-factor residue evaluations at \(q=61,97\)&PARI/GP and
independent Python arithmetic\\
Unit and principal-ideal identities in maximal orders&PARI/GP
exact ideal factorizations\\
General resultant identity and independent pilot sieve&
Symbolic integer arithmetic (SymPy) and conventional proof\\
Mathematical bridge to geometric integral points&Conventional argument
in this manuscript; not fully formalized in Lean\\
\bottomrule
\end{tabular}
\end{table}

The provided replay used Lean~4.19.0 and PARI/GP~2.19.1;
the exact arithmetic certificates were also replayed using
PARI/GP~2.15.2. In the denominator-29 case the required
end marker is \texttt{BSD114\_VERIFY\_ALL\_OK}, with eight
verified ideal and residue rows. In the other two cases
the required markers \texttt{STAGE2\_ALL\_OK 61} and
\texttt{STAGE2\_ALL\_OK 97} follow 21 and 18 verified ideal and
orbit rows, respectively. A strict transcript checker is supplied
because PARI may continue after individual errors; an exit code
alone is not evidence of a complete successful computation.

\paragraph{Reproducibility and availability.}
The complete certificate implementation is deposited in the public
repository
\url{https://github.com/Riemann15/ThreeCubes114-Certificates},
at commit
\href{https://github.com/Riemann15/ThreeCubes114-Certificates/commit/247bae3}
{\texttt{247bae3}}. The denominator-29 certificate is in the root
project; the denominator-61 and denominator-97 certificates are in
\href{https://github.com/Riemann15/ThreeCubes114-Certificates/tree/247bae3/stage2}
{\texttt{stage2/}}. The latter contains the Lean modules, frozen
compact factors, replay scripts, independent Python checks and
verification logs.
The author's GitHub CLI reports successful hosted verification for
the initial certificate
(\href{https://github.com/Riemann15/ThreeCubes114-Certificates/actions/runs/51527292496}
{run 51527292496}) and the two additional sections
(\href{https://github.com/Riemann15/ThreeCubes114-Certificates/actions/runs/51551199258}
{run 51551199258}). The second workflow builds the Lean project, replays the PARI
certificates and checks the transcript and compact factors in Python.
The computational scope is given in Table~\ref{tab:verification};
the printed tables do not replace replay of the full certificates.

\section{Conclusion}

The closed resultant formula provides an explicit finite reduction for
individual rational tangent sections of a diagonal cubic surface.
At \(114\) the three selected sections produce \(8,21,18\)
remaining divisors after the projective sieve; all are eliminated
by exact ideal and unit-residue certificates.
The result therefore excludes three specified tangent planes (and
their coordinate permutations) without a bound on the height of
an integral point in those planes.

Neither this calculation nor the general reduction supplies a
covering of all integral points of \(S_{114}\) by the tested
sections. It consequently does not establish either the existence
or the nonexistence of a triple of integers summing cubically to
\(114\). The next mathematical question is whether useful families
of sections can be chosen and controlled uniformly. The general
finite reduction belongs to the setting of established integral-point
and Thue methods; we make no claim of priority for those methods
or for general modular unit-sieving principles. The reproducible
specialized certificates constitute the concrete outcome of this work.

\paragraph{AI assistance and review status.}
The research exploration, mathematical derivations, code, computational
certificate design and drafting of this manuscript were substantially
assisted by ChatGPT. The exact checks reported above were run on
the supplied data. The revised preprint is supplied for the named author's
mathematical review and approval; no independent human referee
has certified the argument. The AI system is not an author.
These distinctions are disclosed to support transparent assessment
of both the mathematical proofs and the computational evidence.

\end{document}